\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Cqs}{C_{\mathrm{qs}}}
\newcommand{\Cqa}{C_{\mathrm{qa}}}
\newcommand{\tr}{\operatorname{Tr}}
\title{Exact spatial membership for a fixed rational correlation table}
\author{requirebuzz}
\date{Unrefereed preprint, 20 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For one fixed finite Bell scenario, exact membership of rational full tables in the spatial quantum correlation set is lightface \(\Sigma^1_1\)-complete. The hardness remains when every input is promised to lie in the closure of the finite-dimensional quantum correlation set. The reduction uses a fixed modular source and a two-sided cut construction: three rational marker coordinates detect the active sector while finite-dimensional cut strategies absorb the other coordinates.
\end{abstract}

\begin{theorem}
There are fixed finite sets of Alice and Bob questions and answers for which deciding rational full-table membership in \(\Cqs\) is \(\Sigma^1_1\)-complete under computable many-one reductions. The hardness reduction outputs tables in \(\Cqa\).
\end{theorem}

A full table specifies the probabilities for every question and answer pair, including pairs whose answers are not constrained by a game. A spatial strategy here uses a normal state on a Hilbert-space tensor product, with no dimension bound. The theorem concerns exact membership, not whether an input Boolean game has any perfect strategy. Our result conflicts with the statement about general spatial membership in the introduction of \cite{fms}, not with its Theorem 1.1 for the approximate and commuting models. We use the modular-relation compiler of \cite[Appendix A]{dm}.

\section{The fixed source}
Encode a binary stream \(b\) by \(t(b)=\sum_{j\ge1}b_j4^{-j}\).
A fixed universal interpreter reads an input stream and a witness stream. The input begins with a \(1\), then \(e\) zeros, then a \(1\). For the hard instances all subsequent digits are zero. The first witness digit selects one of two modes. In the first mode the interpreter looks for an additional \(1\) after the input delimiter, and emits forever if one is found. In the second mode it reads a list of natural numbers written as runs \(0^g1\) from the witness, runs program \(e\) on each successive completed prefix, and emits once after each acceptance. It stops emitting on rejection, or on a nonterminating query. A witness with only finitely many completed entries produces only finitely many emissions in this mode. The first mode supplies accepting inputs converging to every hard input, by moving the extra \(1\) to infinity.

For specificity one may use three-counter programs with operations accept, reject, \(\mathrm{inc}(j)\), and decrement with zero test, \(j=0,1,2\). Encode each instruction by three unary fields, opcode and two destinations, read least significant first in the binary expansion of \(e\); a sentinel \(1\) marks the end. To implement fetch the fixed interpreter copies \(e\), skips the designated number of instructions, and reads the three fields by division by two with remainder. Division is implemented by removing pairs into a fresh counter; the leftover parity is stored in the finite control. Input prefix codes start with binary \(1\) and append the witness run and its terminal \(1\). A binary append updates the prefix-code register by doubling and adding the bit. This is a fixed finite control with finitely many unbounded natural counters. Universality of the underlying three-counter programs is standard; see \cite[Theorem 5.1]{fms}. In particular a primitive-recursive tree on finite lists of naturals has an effectively obtained program \(e\) deciding its prefix predicate. On the hard input there is an infinitely emitting witness exactly when that tree has an infinite branch.

Here is a finite typed source presentation of this process. All state labels, guard cells and the root are projections in the centralizer of a faithful density \(h_0\). Each real register is a centralizing positive contraction, and a counter \(d\) is encoded by \(2^{-d}\). Use one projection per control state and partition it into cells for the branches. On a cell \(L\), counter zero means \(CL=L\), counter one means \(CL=L/2\), and counter at least two means \(4CL+S=L\), with \(S\) a positive contraction supported on \(L\). For the nonzero branch of a zero test use \(2CL+S=L\). A stream bit \(a\in\{0,1\}\) satisfies \(3(4Y-aI)L=S\), again with \(S\) a supported positive contraction. These equations imply the relevant commutations by taking adjoints, and the intervals selecting the branches are disjoint. The next stream value is \(4Y-aI\). Reset, copy, increment, decrement and binary append use the expressions \(1,1/2,C,C/2,2C,C^2,C^2/2\), as appropriate. On a transition using \(X\) and guard \(L\), impose \(P_{\rm next}XL=XL\) and \(C_{\rm out}XL=XLF\) for each register update expression \(F\). Unsupported values of the registers are immaterial. The root choices \(T,W\) commute and are supported on the root \(R\); impose \(0\le 3T,3W\le R\) by supported slack. Initialize the input and witness registers there. These relations use rational coefficients.

Use one slot for the continuing clock spine, two for readout rays, four for burst children, and four for terminal leaves. Each slot \(X\) has \(h_0X=Xh_0/2\), and \(X^*X\) equals its declared domain, a sum of disjoint cells. Require pairwise orthogonal ranges and \(\sum_X XX^*=I-R\). Root successors initialize all counters at zero; the spine depth counter \(N\) advances at every step and \(K\) advances on emissions only. The absolute depth at counter \(N\) is \(N+1\). At an emission impose, on its guard, \(C_N=C_L C_K/2\), where \(C_L\) encodes the credit \(L=N-K-1\). Keep four terminal leaves, and when \(L>0\) add four burst successors, decrementing their credit at each successive layer until zero. The spine takes one initial silent step and emits at most once per step. Credit zero and positive credit use the same disjoint intervals as a zero test. Explicitly require the two clock counters to commute with the emission guard. The four burst slots use the common burst projection partitioned by the credit test, so this description has finitely many projections and relations. The only terms with two modular symbols are the domain, range orthogonality, and range cover identities.

The readout rays start with scalar values \(T\) and \(T^2\); on each ray choose a binary projection \(Z_j\) and propagate \(A_j\mapsto2A_j-Z_j\) with the values restricted to \([0,1]\). Readout two is the projection \(R+Z_2\), with \(Z_2\) on its ray and orthogonal to the root. The two readout ports in the source are \(P_1=Z_1\) and \(P_2=R+Z_2\). The backward argument does not require the digits of the two readouts to be unique.

\begin{lemma}
A normal realization of the source with
\(\tr(h_0P_1)=t/5\) and \(\tr(h_0P_2)=(1+t^2)/5\)
exists exactly when the interpreter admits an infinitely emitting witness at input \(t\) in the stated hard family.
\end{lemma}
\begin{proof}
In each positive density eigenspace choose a simultaneous eigenbasis for the two commuting root registers on its root subspace. These eigenspaces are finite. The guarded equalities transport the known scalar values of the counters and stream residues at every step, selecting exactly one branch of each test. The nonzero descendants from different root and slot words are orthogonal: cancel the common final slots, and then distinct ranges are orthogonal, as are roots and nonempty words. Conversely a positive density eigenspace is spanned by these descendants. Apply the range cover and trace backwards; every nonzero predecessor doubles the eigenvalue, so backwards recursion stops at the root in finitely many steps. This also excludes an additional rootless sector.

A root of density weight \(\lambda\) contributes \(4\lambda\) from itself and the three infinite rays (counting the spine). At emission \(K+1\) the four terminal leaves weigh \(\lambda 2^{-N}\) and the burst contributes \(\lambda 2^{-N}(2^{N-K-1}-1)\). The total weight is at most \(5\lambda\), with equality precisely at infinite emission. Write \(r\) for the sum of root weights. Thus \(r\ge1/5\). The readout recursion telescopes with halved weights, giving \(x=\sum\lambda t_\lambda\) and \(y=r+\sum\lambda t_\lambda^2\). Cauchy--Schwarz gives \(y\ge r+x^2/r\). At the stated readings, this forces
\[
 (r-1/5)(1-t^2/(5r))\le0 .
\]
The second factor is positive for \(0\le t\le1/3\). Thus \(r=1/5\), all positive roots have input \(t\) by equality in Cauchy--Schwarz, and all emit infinitely. Conversely, an accepting witness gives a one-root model on its classical tree with diagonal density \(2^{-d}/5\) at depth \(d\); the allowed arrows are partial permutations, the registers have the indicated diagonal values, and binary expansions give the readouts. The same model before normalization exists for a nonaccepting witness, with total mass between four and five.
\end{proof}

\section{A finite game with a marked active part}
Apply \cite[Appendix A.1--A.6]{dm} to the fixed source. Use its two flagged bridges, scalar frame, graph projections and rational rows. Call the synchronous graph, row, scalar and parameter questions \(A\), the inner flagged bridge with its frame refinements \(B\), and the outer bridge with the graph refinements \(C\). Any synchronized two-valued event used by two modules is duplicated; a path of eight new synchronous binary questions connects the copies. A context or sign is not duplicated as a synchronized sign: its named flag, corner, axis and frame marginal events are the transported binary questions. For the outer graph refinements the transported event is the actual graph projection. Retain context and sign calibrations inside their own modules. Add four binary end questions \(U,U_1,U_2,V\), by four separate paths from the \(A\)-ports \(f,P_1,P_2,f\), respectively. For a source projection \(P_j\) the direct port can be included using the supported reflection \(u_j=I-2f+2P_j\) and scalar reference \(2f-I\), giving \(u_j+(2f-I)-I=2P_j-I\). Thus its graph parameter is exactly the desired source event.

Add a synchronized binary switch for each module and each intermediate path vertex. All its questions have an additional OFF outcome and must be OFF exactly when that switch is off. A rule between old questions is tested only when both are on. For each switch pair require a joint question with sharp matched marginals; for each synchronous question require a joint question with each switch. For each basic non-synchronous sign require the individual refinement by each switch, tested against that switch and the unrefined opposite calibrations. The latter tests use the old coarse answer ignor\-ing the added bit; they do not identify Alice's and Bob's signs. The existing graph and frame refinements stay as single-label refinements. Require \(U_j\le U\) through the zero event, and require that \(U\) yes jointly with any switch off cannot coincide with \(V\) yes. All this specifies finitely many question types and rules, with constants independent of the input. If answer lengths vary, zero-pad.

In a perfect strategy purify, then restrict to the positive Schmidt supports. Matching synchronized marginals implies projective mirrors; sharp joint marginals commute and the joint effects are their products. For a basic sign refined by any switch, first compress to its own ON support. Calibration to the opposite context forces the same retained answers and the same summed two-sign support. On the two-sign support the zero tests against the original opposite sign force the refined coarse sign to satisfy the same vector identity as the original sign (the sign \((-1)^{xy}\) depends on the two settings). The restricted state has faithful marginal on that sign support by \cite[Lemmas 4.1--4.2, equation (13)]{dm}. Hence the two coarse sign effects coincide as operators. The switch marginal is sharp, so the refinement is their actual product with that switch, and the original sign commutes with every switch. The older graph and frame refinements are products by the same calibration. No synchronization of signs is used.

Let \(D\) be the intersection projection of all switches. The end rules imply \(UV=DUV\) and \(U_jV=DU_jV\) on the matched support, without requiring \(U,V\) to commute globally. Thus positive \(p(U{\rm\,yes},V{\rm\,yes})\) gives a nonzero all-ON sector. Compression to \(D\) preserves the local rules. Every path now identifies its endpoints, so Appendix A of \cite{dm} applies to the original assembled rules and recovers \(f,P_1,P_2\) with normalized source density. The three marker probabilities are a common nonzero scalar times
\[
 (1,\tr(h_0P_1),\tr(h_0P_2)).
\]
In a standard all-ON one-root model their values are
\((1/81,t/405,(1+t^2)/405)\).

\section{Finite cut models}
Fix a nonempty subset \(J\) of the first five intermediate positions. Turn those positions off on every path and leave every other switch on. Set the \(U\)-side end effects equal to \(\alpha(f,P_1,P_2)\) and the \(V\)-side end effect to \(\beta f\). Take the three real polarities \((\alpha,\beta)=(1,0),(0,1),(0,0)\). Each active component of a cut path copies an end if it contains one, and otherwise copies the \(A\)-port. Both ends cannot be in one component. An end lost under a polarity is represented by the zero projection. The marker is zero.

We give the finite approximation in sufficient detail to preserve exact zeros. Truncate the source tree by depth, retaining the whole finite scaffold and the scalar factors. Each positive eigenspace of the original total density is finite. For \(A\), keep all old measurements on complete eigenspaces; on a partially retained eigenspace use copies of the complete \(A\) model from one fixed positive eigenspace. A common extra amplification by the dimension of that eigenspace makes every leftover dimension divisible by it. The copied model works for scalar density on each part and preserves every \(A\)-local zero. The inner bridge \(B\) is the canonical inner factor, inactive outside the outer flag, and its frame refinements are on a separate scalar factor. The outer bridge \(C\) is the canonical outer factor; keep each transported graph projection as identity on the outer factor tensored with a spectator projection commuting with the spectator density. On complete spectator eigenspaces use the original projections, and on incomplete ones use zero. This preserves commutation with all outer signs, even for graphs with off-diagonal entries in the inner index. Each refinement is the actual product, so its coarse zero conditions remain zeros and its graph marginal is correct. The repaired \(A\) and \(C\) graphs need not agree across a cut. Copy the repaired synchronized ends along their respective active components. Deterministic switch outcomes are appended as the reported joint bits. Containment of the end events is maintained on each copied \(A\) component, and a zero polarity makes the cross-marker tests vanish. These are all rule families: module-local rules, rail equality, sharp-marginal switch tests, sign recalibration, and end tests. The construction preserves their zeros for each finite cut, not merely in the limit. Every fixed positive eigenspace eventually is complete, and the truncated normalized state converges in norm.

When input and witness digits are ultimately zero, all source registers and density weights are rational. A rational diagonal positive contraction \(c\) can be encoded by a fixed four-dimensional complex rational unitary. Choose five pairwise anticommuting Hermitian Pauli reflections \(\Gamma_i\) on two qubits, write \(\sum v_i^2=c(1-c)\) with \(v_i\) rational, and use
\[
 U_c=(2c-1)I+2i\sum_i v_i\Gamma_i,\qquad
 (2I+U_c+U_c^*)/4=cI .
\]
Choose \(v_1\) just below the square root and use the rational four-square theorem for the remainder. For partial permutation contractions the polar extension is a permutation on each finite block, and \(V(P\pm i(I-P))\) gives the two required unitaries, with \(P\) the domain. Graphs, scalar projections and row projections then have entries in \(\mathbb Q(i)\): for example, the row blocks of the normalized isometry projection are signed \(V_jV_k^*/d\), with no square root left. Use the same encodings across the original transport before cutting.

Every full-table cell of the finite cut model is rational. In the Schmidt basis a centered entry can contribute only at equal density eigenvalues, giving no irrational weight. Noncentralized sign entries within one bridge join levels with weight ratio two. Alice's flag-to-magic entries are in \(\mathbb Q(i)\), Bob's are in \(\mathbb Q(i)/\sqrt2\), and the paired Schmidt weight supplies \(\sqrt2\); this includes graph refinements because their spectator action preserves the spectator eigenvalue. Two off-diagonal terms from different bridges never meet in a matrix position: the inner sign fixes the outer index and the outer sign changes it. The centered parts of the sign effects, like ordinary context effects, are rational complex matrices. Hence every term contributes in \(\mathbb Q(i)\) and its real probability is rational.

For arbitrary accepting witness \(w\), use its finite prefixes followed by zeros. Every fixed initial depth stabilizes as a labelled tree, and the normalized total source masses tend to five since every fixed number of emissions is eventually reproduced. The finite set of scaffold eigenvalue ratios means each fixed density eigenspace depends on finitely many depths. Choose the rational encodings above with \(v_1\) approaching the square root, so the remaining coefficients tend to zero; deterministic basis ordering gives stable permutation extensions. This yields strong convergence on finite vectors of all the bounded measurements and norm convergence of the state. Applying finite cuts to the rational models and choosing a diagonal sequence proves convergence of each of the three real cut tables to its corresponding table for \(w\).

\section{Fixed affine centre}
Let \(q\) be an accepting all-ON table. For each \(J\) form an auxiliary table \(f(J)\) by retaining the all-ON effects on active positions, with OFF replacing measurements at cut positions. Each question depends on at most two switch bits: its own bit and an appended one, or two switch bits in a switch-pair query. Each probability is therefore a multi-affine polynomial of degree at most four in the five common layer bits. Inclusion--exclusion expresses \(q=f(\varnothing)\) as the alternating sum over nonempty \(J\). For each fixed \(J\), the difference between \(f(J)\) and the combination of its three real cut polarities with coefficients \(1,1,-1\) has only mixed-polarity contributions. Such a probability is between two effects attached respectively to the two external end regions. It is zero or a signed copy of one of the three marker probabilities. In particular the discrepancy for the alternating sum is a fixed vector \(b(t)\) whose entries are rational polynomials in \(t\), of degree at most two.

Let \(H\) be the rational tables of finite-dimensional exact zero-marker cut or other zero-marker perfect strategies for the same game. Its real affine hull is closed in the finite table space. The preceding limit and coefficient sums give \(q-b(t)\in\operatorname{aff}(H)\). Fix an affine basis \(h_1,\ldots,h_M\) from \(H\), with coordinate functions \(a_i\) on its affine hull. The \(a_i(q-b(t))\) are uniformly bounded on all accepting choices, since the tables and \(b(t)\) are bounded. For sufficiently small fixed rational \(\varepsilon>0\), the rational table
\[
 z(t)=\frac1M\sum_i h_i+\varepsilon b(t)
     =\varepsilon q+\sum_i(1/M-\varepsilon a_i)h_i
\]
has a genuine spatial realization on accepting inputs. The left side is an effective function of rational \(t\); a program may have the finitely many fixed rational basis entries as constants, without an algorithm uniformly extracting them from presentations. The three markers retain the positive common multiplier and specify the two exact readouts. On any hard input \(t\), the added-\(1\) accepting approximants show \(z(t)\in\Cqa\) by continuity. If \(z(t)\) is spatial, compression and the source lemma show that \(e\) has an infinitely accepting witness. Non-well-founded primitive-recursive trees give \(\Sigma^1_1\)-hardness. For membership in \(\Sigma^1_1\), encode a pure separable state and the countable matrix entries of the finitely many bounded POVM effects by real Cauchy names. Positivity and the upper bound by identity are checked by finite-support quadratic forms, sum-to-identity by matrix entries, and the exact Born values by finite state-vector truncation with norm error controlled uniformly by the effect bound. These are arithmetic conditions. Compression to separable Schmidt supports preserves all probabilities, so the upper bound has the claimed generality. This proves the theorem.

\noindent AI tools used: ChatGPT.
\end{document}